\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{3E4A8A}
\definecolor{accent}{HTML}{903E24}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{EFF0FA}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Foundations of Structural Generation Theory: How Long Must a Product Be?},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v1.138},
pdfkeywords={Nonassociative algebras, generation length, multilinear identities, critical classes, growth rates},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/structural-generation.html?edition=r000001-01fa86c13317}
\newcommand{\ed}{https://liyc-math.github.io/structural-generation/w001}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\bk}[2]{\href{\ed/monograph.pdf\#page=#1}{#2}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}

\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.26}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Foundations of Structural Generation Theory: How Long Must a Product Be?}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Title and abstract}{start}\hypertarget{sec-start}{}\label{p-start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Foundations of Structural\\Generation Theory\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}How Long Must a Product Be?\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
What is the shortest length bound under which products of generators span an algebra? For one bilinear product in dimension five with a two-dimensional generating space, the possible lengths are $2,3,4,5,6,8$. We use this gap to introduce a growth problem for classes defined by multilinear identities. The maximal length $\Lambda(N)$ in dimension at most $N$ has the same exponential rate as the maximum obtained by charging only for dimensions outside the generating space. Two cubic identities can force logarithmic growth. Finite lists can also realize $\log_2\Lambda(N)\sim cN^\alpha$ for any polynomial-time computable reals $c>0$ and $0<\alpha<1$. We examine which identities preserve the rate and why even the complete table of maximal lengths can fail to identify the class.
\end{abstract}

\sub{Three rounds, two different lengths}
Over a field $K$ take a basis $x,y,u,v,w$ and start with $S=\langle x,y\rangle$. In both tables set $xy=u$ and $uu=v$. Choose one last product as shown below. All unlisted basis products are zero.

\begin{center}
\begingroup
\begin{tikzpicture}[x=.9cm,y=.92cm,
 line/.style={draw=slate,line width=.7pt},
 pair/.style={fill=white,text=blue,inner sep=2.2pt,font=\normalsize},
 top/.style={fill=wash,minimum size=18pt,circle,inner sep=0pt,text=ink},
 leaf/.style={inner sep=1.5pt,font=\normalsize,text=slate},
 lab/.style={font=\sffamily\normalsize\bfseries,text=accent}]
\newcommand{\branchpair}[2]{
  \draw[line] (#1-.42,#2-1)--(#1,#2)--(#1+.42,#2-1);
  \node[pair] at (#1,#2) {$u$};
  \node[leaf,fill=white] at (#1-.42,#2-1) {$x$};
  \node[leaf,fill=white] at (#1+.42,#2-1) {$y$};}
\draw[line] (-2.5,-2)--(-1.5,-1)--(-.5,-2) (-1.5,-1)--(0,0)--(1.5,-1);
\node[pair] at (-1.5,-1) {$v$};
\branchpair{-2.5}{-2}\branchpair{-.5}{-2}\branchpair{1.5}{-1}
\node[top] at (0,0) {$w$};
\node[lab] at (0,-3.8) {$vu=w$\enspace$\cdot$\enspace Six leaves};
\begin{scope}[xshift=7.9cm]
\draw[line] (-3,-2)--(-2,-1)--(-1,-2) (1,-2)--(2,-1)--(3,-2)
            (-2,-1)--(0,0)--(2,-1);
\foreach \a in {-2,2}{\node[pair] at (\a,-1) {$v$};}
\branchpair{-3}{-2}\branchpair{-1}{-2}\branchpair{1}{-2}\branchpair{3}{-2}
\node[top] at (0,0) {$w$};
\node[lab] at (0,-3.8) {$vv=w$\enspace$\cdot$\enspace Eight leaves};
\end{scope}
\end{tikzpicture}
\endgroup
\end{center}

Each tree has depth three. Each occurrence of $v$ requires two copies of $u$, and each $u$ requires two inputs. The last product therefore needs six leaves on the left and eight on the right. Can the same dimensions ever give seven?

{\smalltype\color{slate}\textbf{Keywords}\enspace Nonassociative algebras, generation length, multilinear identities, critical classes, growth rates.\par
\textbf{Mathematics Subject Classification (2020)}\enspace Primary 17A01. Secondary 17A50, 17A30.\par}

\foot{\textbf{Scope}\enspace Selected results from the eight volumes of \href{\site}{web edition w001} \cite{Book}. See the \pg{map}{reading paths} and \pg{atlas}{source guide}.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{What counts as a short product?}{01\quad RESEARCH PROGRAM}
Start with a nonzero subspace $S$ generating a finite-dimensional algebra $A$ over a field $K$. For now there is one bilinear product. A word is an ordered binary tree. Each leaf takes an independently chosen value in $S$, and each internal vertex multiplies the values of its two children in order. We allow every bracketing.

\sub{Keep the span of all shorter words}
Write $|t|$ for the number of leaves of a word $t$, counting repeated inputs each time. Let $F_0=0$ and put
\[
                F_j=\operatorname{span}_K\{t(s_1,\ldots,s_{|t|})
                         : |t|\le j,\ s_i\in S\}.
\]
The generation length $L(A,S)$ is the first $j$ for which $F_j=A$. Linear combinations cost no additional leaves in this definition. With $F_iF_j$ denoting the span of products of the two spaces, splitting a word at its root gives
\[
           F_1=S,\qquad F_n=S+\sum_{i=1}^{n-1}F_iF_{n-i}.
\]
In both opening tables $F_2=F_3=\langle x,y,u\rangle$. Yet $v$ enters at length four. A pause of one step need not signal that generation has finished.

\sub{Reading paths}
\begingroup\smalltab\renewcommand{\arraystretch}{1.46}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}YY@{}}
\toprule
\textbf{Question}&\textbf{First calculation}&\textbf{Where it leads}\\\midrule
\pg{gap}{Which lengths occur?}&The missing seven and the grading, pp.~\pg{gap}{3}--\pg{grading}{4}&Budgets and the rate, pp.~\pg{budgets}{5}--\pg{generators}{7}\\
\pg{laws}{How slowly can lengths grow?}&Two cubic identities and prescribed growth, pp.~\pg{laws}{8}--\pg{realize}{9}&Sharp lower bounds and codimensions, pp.~\pg{slow}{12}--\pg{price}{13}\\
\pg{cores}{What preserves the rate?}&Critical classes and Fibonacci chains, pp.~\pg{cores}{10}--\pg{fibonacci}{11}&Fields, matrices and cubic restrictions, pp.~\pg{fields}{14}--\pg{cubic}{17}\\
\pg{observe}{What can we recover?}&Marked tests and decision problems, pp.~\pg{observe}{18}--\pg{select}{20}&A test of periodicity, \atp{audit}, and open questions, p.~22\\
\bottomrule
\end{tabularx}\par\endgroup

\sub{A second way to count}
A leaf has depth zero. A product has depth one greater than the maximum depth of its factors. Depth measures parallel rounds, since all operations on a given level can proceed together. Length counts every input even when a previously computed value is used twice.
\foot{\textbf{Volume I}\enspace \bk{15}{Definition 2.1 on generated pairs}\sep \bk{9}{Notation and conventions}. Theorems and problem status refer to \cite{Book}.}

\head{gap}{Why is seven missing?}{02\quad AN EXACT SPECTRUM}
Allow any one bilinear product over $K$, with $\dim A=5$ and $\dim S=2$. The possible generation lengths are exactly
\[
                            \{2,3,4,5,6,8\}.
\]

\sub{Each new degree is a sum}
Call $j$ a jump if $F_j/F_{j-1}\ne0$. At a jump choose a word of length $j$ whose value lies outside $F_{j-1}$. Every rooted subtree with $i$ leaves has value outside $F_{i-1}$. Otherwise replace it by a linear combination of shorter words. Multilinearity would put the original value in $F_{j-1}$.

For $j>1$ apply this observation to the two children at the root. The jump $j$ is a sum of two earlier jumps, possibly equal. There are only three dimensions available after degree one. The first new jump must be $2$. If a second occurs, it is $3$ or $4$. After $3$ a third jump is at most $6$. After $4$ the only possible sums above $4$ are
\[
                         1+4=5,\qquad 2+4=6,\qquad 4+4=8 .
\]
A jump adding several directions at once leaves even fewer opportunities.

\sub{Six tables realize the six answers}
Keep $xy=u$ throughout, add the two displayed products in each row and set all other basis products to zero. Give $x,y$ degree one and $u$ degree two.

\begingroup\smalltab\renewcommand{\arraystretch}{1.26}
\begin{tabularx}{\linewidth}{@{}Yccc@{}}
\toprule
\textbf{Length}&\textbf{Product giving $v$}&\textbf{Product giving $w$}&$(\deg v,\deg w)$\\\midrule
2 & $xx=v$ & $yy=w$ & $(2,2)$\\
3 & $xx=v$ & $ux=w$ & $(2,3)$\\
4 & $ux=v$ & $vx=w$ & $(3,4)$\\
5 & $uu=v$ & $vx=w$ & $(4,5)$\\
6 & $uu=v$ & $vu=w$ & $(4,6)$\\
8 & $uu=v$ & $vv=w$ & $(4,8)$\\\bottomrule
\end{tabularx}\par\endgroup

Each nonzero product adds degrees. Thus no shorter word on $x,y$ can contribute to the last degree, and the indicated products attain it. Thus a budget of three extra dimensions can force the use of at least seven leaves, yet no table in this setting first spans the space at length seven.
\foot{\textbf{Volume I}\enspace The six tables illustrate \bk{22}{Section 6 on profiles}. For linear relations see \bk{24}{Theorem 6.4}.}

\head{grading}{Can we keep just the new directions?}{03\quad THE LENGTH GRADING}
Fix a field $K$ and a finite signature $\Omega$ of multilinear operations of arities between two and $r$. Each internal vertex now bears an operation symbol with the corresponding number of children. No constant is available for free. A unit used as an input counts as a leaf.

Let $V$ be a class defined by multilinear identities of degree at least two. Each variable occurs once in every term of a given identity. There may be infinitely many identities. The distinction between formal variables and their values matters. Distinct variables may receive the same element of $S$.

\sub{Project a product to its new degree}
For an operation $\omega$ of arity $a$, grafting gives
\[
          \omega(F_{i_1},\ldots,F_{i_a})\subseteq F_{i_1+\cdots+i_a}.
\]
Changing an input by an element of the preceding filtration space changes the output by an element of the preceding space as well. Hence the operations descend to
\[
                  G=\operatorname{gr}_F A=\bigoplus_{j\ge1}G_j,
                   \qquad G_j=F_j/F_{j-1}.
\]
On homogeneous inputs all terms of an identity have the same total degree. Projecting the identity on representatives to that degree proves it in $G$. By multilinearity this suffices for arbitrary inputs. In $G_j$ every shorter word disappears, leaving the images of words of length exactly $j$ to span the component. This proves generation by $G_1$.

\key{The grading retains $\dim A$, the generating space $G_1=S$, all the imposed identities and the entire sequence of jumps. Its highest occupied degree equals $L(A,S)$.}

\sub{A bound from parallel rounds}
Each round closes the current space under one application of each operation and takes the span with the old space. Until we reach $A$ this gains at least one dimension. With $b=\dim A-\dim S$, at most $b$ rounds suffice, so $L(A,S)\le r^b$.

For one unrestricted product a chain of successive squares attains $2^b$. Associativity instead gives $F_{j+1}=F_j+F_jS$, so a single equality forces stabilization. The bound $b+1$ is attained by the ideal $(x)$ in $K[x]/(x^{b+2})$ generated by $x$.
\foot{\textbf{Volume I}\enspace \bk{15}{Chains of powers and squares}\sep \bk{16}{Section 2 on the length grading and associativity}.}

\head{budgets}{Which dimensions count toward the cost?}{04\quad TWO MAXIMA}
Keep $K$, $\Omega$ and $V$ fixed. For a generated pair the actual excess is $b=\dim A-\dim S$. A budget $B$ allows $b\le B$. If instead we have $N$ dimensions in all and receive exactly $k$ of them as generators, write
\[
       \Lambda(N,k)=\max\{L(A,S): A\in V,\ \dim A\le N,\ \dim S=k\}.
\]
The generating space need not be minimal. Varying its dimension gives two different maxima,
\[
             \Lambda(N)=\max_{1\le k\le N}\Lambda(N,k),\qquad
             M(B)=\max_{k\ge1}\Lambda(k+B,k).
\]
Even in the second maximum, all possible lengths are integers between $1$ and $r^B$. A zero-product space realizes length one.

\sub{What does an extra generator cost?}
At fixed excess we may add a new basis vector to both $S$ and $A$ and set every product involving it to zero. Projection onto the old algebra shows that the length is unchanged. Thus $\Lambda(k+B,k)$ cannot decrease with $k$. At fixed total dimension, increasing $k$ consumes space that could have supported a later jump.

\begingroup\smalltab\renewcommand{\arraystretch}{1.32}
\begin{tabularx}{\linewidth}{@{}Yccc@{}}
\toprule
\textbf{One binary product}&$\Lambda(N,k)$&$\Lambda(N)$&$M(B)$\\\midrule
No defining identities &$2^{N-k}$&$2^{N-1}$&$2^B$\\
Associative &$N-k+1$&$N$&$B+1$\\
Identically zero &$1$&$1$&$1$\\\bottomrule
\end{tabularx}\par\endgroup

\sub{A common rate}
The table follows from \atp{grading} by adjoining annihilator generators. For general identities the least generating dimension attaining $M(B)$ may itself grow. Nevertheless, with $F(B)=\log_2 M(B)$ the rate theorem states
\[
       \lim_{N\to\infty}\frac{\log_2\Lambda(N)}{N}
        =\lim_{B\to\infty}\frac{F(B)}B
        =\inf_{B\ge1}\frac{F(B)}B=:\sigma(V).
\]
The exponential base is $\beta=2^{\sigma(V)}$. The last two rows both give base one, though one length function diverges and the other stays constant. The next two pages prove the comparison and explain the role of the generator count.
\foot{\textbf{Volume I}\enspace \bk{9}{Budget conventions}\sep \bk{41}{Theorem 68.1 on existence and finite bounds}.}

\head{cuts}{Why do the two budgets agree?}{05\quad THE EXPONENTIAL RATE}
Work in the associated grading and list the degrees of a homogeneous basis above the generating space in increasing order, with repetitions. Write
\[
                   1=d_0<d_1\le\cdots\le d_b=L.
\]
Here $b$ is the actual excess, with $d_0=L=1$ if $b=0$. Suppose we want to keep the first $i$ new directions. The span of the rest is an ideal. Even if the cut splits a homogeneous component, every product involving a discarded vector has strictly higher degree. The quotient therefore reaches $d_i$ at cost $i$.

\sub{Change the generating space}
In the original grading declare the retained directions to be additional generators. Every product on $j$ of these enlarged inputs has old degree at most $jd_i$, so reaching the last direction takes at least $d_b/d_i$ inputs. We have proved
\[
               d_i\le M(i),\qquad d_b\le d_i M(b-i).
\]
Apply this to a maximizer at budget $u+v$, cutting at $i=\min(u,b)$. Monotonicity gives $M(u+v)\le M(u)M(v)$. By subadditivity,
\[
        \lim_{B\to\infty}\frac{\log_2 M(B)}B
             =\inf_{u\ge1}\frac{\log_2 M(u)}u=\sigma .
\]
Every finite excess calculation now supplies an upper bound on the rate.

\sub{Pay for the generators}
Let $k(B)$ be the least generating dimension of any model attaining $M(B)$ within the allowance. Every model pays for at least one generator. Thus
\[
                 \Lambda(B+1)\le M(B)\le\Lambda(B+k(B)).
\]
The next page explains why $k(B)=o(B)$. Given $0<\delta<1$, put $B=\lfloor(1-\delta)N\rfloor$. Eventually $M(B)\le\Lambda(N)\le M(N-1)$. Taking logarithms and dividing by $N$ puts the lower and upper limits between $(1-\delta)\sigma$ and $\sigma$. Let $\delta$ tend to zero.

\key{If $\sigma>0$, the least total dimension needed to reach \emph{at least} $d$ leaves is asymptotic to $(\log_2 d)/\sigma$. A jump past $d$ causes no difficulty for this inverse.}
\foot{\textbf{Volume I}\enspace \bk{41}{Theorem 68.1}\sep \bk{44}{Inverting the rate and comparing the normalizations}.}

\head{generators}{How many generators are essential?}{06\quad COMPRESSION}
A word reaching the last degree can contain exponentially many leaves. Keeping every generator used in that word gives a poor estimate. The compression theorem looks instead at the dimensions of the intermediate homogeneous spaces $G_j$.

\sub{Expand through the large spaces}
Choose a threshold $t$ and call $G_j$ large if $j>1$ and $\dim G_j>t$. There are at most $m=\lfloor B/(t+1)\rfloor$ such spaces. Expand the root of a product, then expand each large child until it reaches degree one or a small space. Along any path the degree strictly decreases. Thus the resulting multilinear maps have at most $r^{m+1}$ free inputs from $G_1$.

For each small target ask that the images span it. For a large target ask only that some image survive a chosen nonzero functional. A simultaneous restriction lemma finds one subspace $U\subseteq G_1$ meeting all these requirements. Induction on degree supplies the small vectors used as constants in the expansions. The subalgebra generated by $U$ still reaches the last degree.

\key{With the threshold in Theorem 68.3 this argument gives a uniform allowance $g_r(B)\sim B/\log_r B$. It works over finite fields too. The least cost $k(B)$ can be much smaller.}

\sub{Which quantities stay fixed?}
For each fixed field, the sharper conclusions of Theorem 91.1 are
\[
 \begin{aligned}
       k(B)&=o(\sqrt B) &&\text{for each fixed system},\\
       \sup_{\text{systems of arity }\le r}k(B)
            &=\sqrt{2(r-1)B}+O_r(1).
 \end{aligned}
\]
The proof of the first line argues by contradiction. Costs comparable to $\sqrt B$ along a subsequence force a positive rate after changing generators and truncating. Yet at positive rate the concentration of dimensions already excludes such costs. In the second line one may choose fresh identities at every budget.

The next example shows that the distinction between a fixed generating dimension and a slowly increasing one already matters for two cubic identities. At excess $31$ they require five generators for the maximum. At excess $63$ they require six.
\foot{\textbf{Volume I}\enspace \bk{42}{Lemma 68.2}\sep \bk{43}{Theorem 68.3}\sep \bk{105}{Theorem 91.1 and the change of quantifiers}.}

\head{laws}{Why can a long comb be expensive?}{07\quad AN EXACT LOGARITHMIC LAW}
Over a field of characteristic different from two, impose the two cubic identities
\[
                       x(yz)=0,\qquad (xy)z+(xz)y=0 .
\]
Every surviving word is a left comb. Its successive right multiplications $R_y(x)=xy$ anticommute, and $R_y^2=0$. Suppose the last new direction is represented by
\[
                     R_{y_h}\cdots R_{y_1}x\notin F_h
                 \qquad (x,y_1,\ldots,y_h\in S).
\]
The $y_i$ must be independent, so $h\le k$. Why should this word require more than $h$ extra dimensions?

\sub{Test a subset by its complement}
For $I\subseteq\{1,\ldots,h\}$ retain just the multiplications indexed by $I$, in order. At fixed $|I|=j$, the resulting vectors are independent modulo $F_j$. Indeed, apply the multiplications complementary to one selected subset. Every other term repeats an operator and vanishes. The chosen term recovers the full word up to sign, whereas $F_j$ maps into $F_h$. Summing over $j\ge1$ costs $2^h-1$ dimensions.

\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}Yrrrrr@{}}
\toprule
\textbf{Number of right multiplications $h$}&1&2&3&4&5\\\midrule
Least excess &1&3&7&15&31\\
Least total dimension &2&5&10&19&36\\\bottomrule
\end{tabularx}\par\endgroup

\sub{Attaining the count}
Identify one of $k$ generators with the empty exterior product. Add a vector for each nonempty subset of $h$ labels. Let the first $h$ generators act on the right by exterior multiplication on this subset space including the empty product, killing the other generators. Every added vector acts by zero on the right. Both identities hold and the full subset first appears at length $h+1$.

\key{Consequently $\Lambda(k+B,k)=1+\min\{k,\lfloor\log_2(B+1)\rfloor\}$. Every fixed generating dimension gives bounded length, while $\Lambda(N)=\log_2 N+O(1)$.}
\foot{\textbf{Volume II}\enspace \bk{163}{Lemma 10.1 and Theorem 10.2}\sep \bk{164}{Exterior multiplication model}.}

\head{realize}{Can we prescribe an intermediate law?}{08\quad REALIZATION AND PROFILES}
The logarithmic example has rate zero. So do lengths growing faster than every polynomial but slower than every exponential. How precisely can finitely many identities specify growth in this interval?

\key{For polynomial-time computable real numbers $0<\alpha<1$ and $c>0$, a finite list of integral multilinear monomial and binomial identities in one bilinear product gives, over every field,
\[
          \log_2\Lambda(k+B,k)\sim cB^\alpha,\qquad
          \log_2\Lambda(N)\sim cN^\alpha .
\]
The first estimate holds uniformly in $k$. A separate construction uses several products and only cubic identities.}

Computing a parameter here means finding a rational approximation within $2^{-m}$ in time polynomial in $m$. This imposes no time bound on computing $\Lambda$.

\sub{Balance two constraints}
In the construction a comparison of width $h$ can run for $P(h)\sim Ah^\nu$ steps. With $s$ tracks and a dimension factor $\gamma$ for the chosen presentation, the optimization governing logarithmic length is
\[
      \max_{h\ge1}\min\left\{P(h),\frac{B}{\gamma h^{2s}}\right\}.
\]
The two quantities balance at $h\sim(B/(\gamma A))^{1/(\nu+2s)}$. Widths below this scale are limited by the running time, larger widths by dimension. This gives $\alpha=\nu/(\nu+2s)$ and $c=A^{1-\alpha}\gamma^{-\alpha}$. Encoding the comparisons with one product changes $\gamma$, so the construction adjusts $A$.

\sub{Where do the dimensions go?}
For these particular systems, models attaining the leading equivalent with actual excess $B$ and $L\to\infty$ have a further property,
\[
          \sup_{0\le x\le1}
          \left|\frac{\dim F_{\lfloor L^x\rfloor}-k}{B}-x\right|
                       \longrightarrow0 .
\]
For example, the interval from $L^{1/4}$ to $L^{3/4}$ accounts for half the extra dimensions asymptotically. Near equality forces the selected widths close to their balancing value, leaving little spare dimension to concentrate in any one range. This profile conclusion uses the construction as well as the numerical law.
\foot{\textbf{Volume II}\enspace \bk{335}{Lemma 51.2 and Theorem 51.3}\sep \bk{337}{Theorem 51.6 on the internal profile}.}

\head{cores}{Which identities can we add for free?}{09\quad CRITICAL CLASSES}
Fix a class $V$ of positive rate. Adding identities can only decrease its maxima. A \emph{core} of $V$ is a subclass $C$ of the same rate that is critical, meaning that every proper multilinear subclass of $C$ has strictly smaller rate. Throughout this comparison the field and signature stay fixed.

\sub{Can an infinite descent lose the rate?}
Take a descending chain $V_1\supseteq V_2\supseteq\cdots$. At excess $B$ the associated grading has no degree above $r^B$. Every higher identity therefore holds automatically in that grading. For each remaining degree the ascending spaces of identities on named variables stabilize, since only finitely many monomials exist. One stage suffices for this whole budget. It follows that
\[
     M_{\cap_i V_i}(B)=\min_i M_{V_i}(B),\qquad
     \sigma\Big(\bigcap_i V_i\Big)=\inf_i\sigma(V_i).
\]
The second equality interchanges the infimum over stages with the infimum over budgets on \atp{cuts}.

\sub{Construct a core}
Start at $V_1=V$. At stage $d\ge2$, among the subclasses of $V_{d-1}$ retaining the rate, maximize the dimension of the degree-$d$ identity space. Adjoin a basis of this space to obtain $V_d$. The chosen subclass lies inside $V_d$, so the rate survives. The intersection $C$ retains it too. A further subclass of $C$ retaining the rate cannot add an independent identity in \emph{any} degree $d$, by the maximizing choice made at that stage.

\key{A core exists. It is unique precisely when any two finite lists that separately preserve the rate also preserve it together. Indeed, separate choices can be extended to cores, and two distinct cores have an intersection of strictly lower rate. A finite portion of their combined laws already witnesses that drop.}

The proof supplies neither an algorithm for choosing the lists nor a bound on the degrees needed to define their intersection.
\foot{\textbf{Volume III}\enspace \bk{413}{Definition 98.7 and Theorem 98.8}\sep \bk{414}{Proof and criterion for uniqueness}.}

\head{fibonacci}{Can a core need infinitely many laws?}{10\quad FIBONACCI GROWTH}
Use four products $\mu_i$ with subscripts modulo four. If the left child of $\mu_i$ is a product, its label must be $i-1$. A product on the right must have label $i-2$. Set each forbidden composition to zero. These 24 cubic identities define a parent class $P$.

\sub{Two different predecessors}
Choose a homogeneous basis above degree one from actual products and record their labels. No such basis vector can occupy both slots of a nonzero product, since its label would have to meet two different requirements. After the first new degree $2$, each successive degree is bounded by the sum of the preceding two in the ordered basis list.

Take any finite interval of consecutive indices and retain only the products
\[
                      \mu_{j\bmod 4}(e_{j-1},e_{j-2})=e_j .
\]
Give the first two vectors degree one. Their sum alone generates every later vector, starting by multiplying the sum with itself under the appropriate label. In this subalgebra each new direction costs exactly its Fibonacci degree.

\key{Let $C$ be defined by all common multilinear identities of these chains. With $f_1=f_2=1$ and $f_{j+2}=f_{j+1}+f_j$,
\[
                 \Lambda_C(k+B,k)=\Lambda_P(k+B,k)=f_{B+2}.
\]
Adjoining annihilator generators handles every $k$. Both rates equal $\log_2((1+\sqrt5)/2)$.}

\sub{What the maxima conceal}
A strict loss in the recurrence away from the beginning forces a definite proportional loss over four steps in the proof. Optimal rate forces arbitrarily long exact runs, from which one extracts every finite chain as a subquotient. Thus $C$ is the unique core.

Yet $C$ has no finite identity basis. The degrees in which lower-degree identities fail to imply all new identities are $3,7,9,11,\ldots$. In degree $2m+3$ for $m\ge2$, a model of dimension $m+4$ obeys every lower-degree identity of $C$ while violating one in that degree.
\foot{\textbf{Volume III}\enspace \bk{444}{Theorem 102.1}\sep \bk{445}{Lemmas 102.2--102.3}\sep \bk{447}{Theorem 102.6 on essential degrees}.}

\head{slow}{How slowly can length diverge?}{11\quad THE SHARP LOWER BOUND}
Write $P_d(V)$ for the space of multilinear polynomials on $d$ named inputs modulo the identities of $V$. A degree survives if $P_d(V)\ne0$. Let $N(d)$ be the least total dimension giving length exactly $d$. For every surviving degree $d\ge2$, in a finite signature $\Omega$,
\[
                   N(d)\le C_\Omega^d d^{d/4},
                   \qquad C_\Omega=5(|\Omega|+2)^3 .
\]

\sub{Where does the quarter come from?}
Choose a nonzero functional $f$ on $P_d(V)$. Pair a word with a context, a tree with one vacant slot, by applying $f$ after insertion. Keep only the multidegree in which every name appears once. Quotienting by the common kernel preserves a nonzero top value. The problem becomes bounding ranks.

For a split of the names into sets of sizes $i$ and $d-i$, the row and column ranks are controlled by permutation orbits of the \emph{same} functional. Lemma 351.1 chooses it so that each block has rank at most
\[
                   2^d(\sqrt{2d})^{\min(i,d-i)} .
\]
The worst split has smaller side at most $d/2$. Shapes and choices of names cost only an exponential factor. This gives the power $d/4$.

\sub{Invert the dimension estimate}
Set $\psi(X)=\log_2 X/\log_2\log_2 X$. Solving $\log_2 X\sim\frac14d\log_2 d$ suggests $d\sim4\psi(X)$. For an unbounded class, some degree in $[m,m+r-2]$ survives for each $m\ge2$. In a sufficiently large surviving tree, repeatedly replace a deepest internal vertex and its children by a fresh variable. The new tree survives by substitution and loses at most $r-1$ leaves per step.

\key{Every unbounded class satisfies $\Lambda(X)\ge\lceil4\psi(X)\rceil$ beyond a threshold depending only on the signature. A single computable integral list in one binary product achieves $\Lambda(X)\sim4\psi(X)$ uniformly over fields and unbounded subclasses.}

This example uses identities of unbounded degree. The logarithmic law on \atp{laws} uses just two cubics. Whether a finite list can cross below logarithmic growth while remaining unbounded is open.
\foot{\textbf{Volume IV}\enspace \bk{563}{Lemma 114.5}\sep \bk{741}{Lemma 351.1 and Theorem 351.2}\sep \bk{755}{Theorem 357.2}\sep \bk{828}{Theorem 374.1 on inversion}.}

\head{price}{How many polynomials must survive?}{12\quad MULTILINEAR CODIMENSIONS}
Now fix a field and a positive rate $s\le1$. Allow the finite binary signature to vary. With $c_d=\dim P_d(V)$ define
\[
         \eta(V)=\liminf_{d\to\infty}\frac{\log c_d}{d\log d},
         \qquad I(s)=\min_{\sigma(V)=s}\eta(V).
\]
The denominator measures the scale of $\log(d!)$. Ordering the names costs at most $d!$ possibilities and the number of labelled tree shapes grows at most exponentially. Thus $\eta\le1$. Passing to a core preserves $s$ and can only decrease each $c_d$. Consequently the minimum over critical classes agrees with the unrestricted one.

\sub{An explicit part of the inverse formula}
For $0<s\le1/2$ Theorem 295.1 gives
\[
                 I(s)=\frac1{Q(1/s)},\qquad
                 Q(\mu)=\sum_{j\ge1}\frac{\lfloor j\mu\rfloor}{2^{j+1}} .
\]
For example, at $s=2/5$ the floor removes a half on odd indices. Since $\sum_{j\ge1}j/2^{j+1}=1$, we obtain
\[
             Q(5/2)=\frac52-\frac12\sum_{j\ \mathrm{odd}}\frac1{2^{j+1}}
                        =\frac73,\qquad I(2/5)=\frac37 .
\]
Above $1/2$ the optimization may also involve tripling. A calculation at $13/24$ on \atp{audit} illustrates the resulting arithmetic.

\sub{Can a finite list attain the minimum?}
A minimizing class exists at every rate. A finitely based one exists exactly when $I(s)$ is rational. Requiring that same class to be critical excludes one further rate,
\[
                             s_3=\frac{\log_2 3}{3}.
\]
At $s_3$ every core of a finitely based minimizer still attains the minimum but requires identities of unbounded degree. In all affirmative cases for critical finite attainment one ordered product suffices.
\foot{\textbf{Volume IV}\enspace \bk{662}{Equation (283.1)}\sep \bk{702}{Theorem 295.1}\sep \bk{726}{Theorem 300.1}\sep \bk{735}{Theorem 309.1}.}

\head{fields}{Which primes can raise the rate?}{13\quad CHANGE OF CHARACTERISTIC}
Fix a list of integral multilinear identities, possibly infinite. Write $\sigma_0$ and $\sigma_p$ for its geometric rates, computed over $\overline{\mathbb Q}$ and $\overline{\mathbb F}_p$ respectively. The word geometric matters. Extending a field retains each existing model after scalar extension and can make more generation profiles available.

\sub{First fix a dimension bound}
A profile lists the dimensions of the graded pieces, starting with the generators. To realize a given profile take the free tree algebra on that many generators and truncate above its last degree. In each degree choose a quotient of the prescribed dimension. Requiring the kernels to form an ideal and to contain all relations gives closed conditions on a product of Grassmannians.

The parameter space is projective over $\mathbb Z$. Its image in $\operatorname{Spec}\mathbb Z$ is closed. A profile present in characteristic zero therefore occurs at every prime. One absent there can occur at only finitely many primes. There are finitely many profiles at bounded total dimension.

\sub{Then choose a single excess budget}
By compression, bounded excess maxima need only bounded total dimensions. Given $\varepsilon>0$, choose $b$ with $\log_2 M_0(b)/b<\sigma_0+\varepsilon$. Outside finitely many primes,
\[
       \sigma_0\le\sigma_p\le\frac{\log_2 M_p(b)}b
                    =\frac{\log_2 M_0(b)}b<\sigma_0+\varepsilon .
\]

\key{The complete conditions for arbitrary integral lists of maximum arity $r$ are
\[
             0\le\sigma_0\le\sigma_p\le\log_2 r,\qquad
             \lim_{p\to\infty}\sigma_p=\sigma_0 .
\]
One symmetric $r$-ary operation suffices for the converse. The construction attains the prescribed rate over every field of each characteristic.}

For instance, choose any set $E$ of primes and take $\sigma_0=0$, $\sigma_p=1/p$ on $E$, zero elsewhere. This realizes exactly $E$ as the set of positive-rate primes. The construction allows a list with no effective enumeration.
\foot{\textbf{Volume V}\enspace \bk{887}{Theorem 125.1 on profiles}\sep \bk{888}{Theorem 125.2}\sep \bk{891}{Theorem 125.6}\sep \bk{901}{Corollary 126.8}.}

\head{matrices}{When does a matrix give the base?}{14\quad RANKS AT A CUT}
For a positive-rate critical class $C$, put $\beta=2^{\sigma(C)}$. If $\beta$ is the spectral radius of a nonnegative integer matrix then it is an eigenvalue and hence an algebraic integer. A sufficient condition uses how many earlier directions can still affect the future.

\sub{Measure that dependence}
In a length grading $G$ cut after an occupied degree $d$. Put $P=\bigoplus_{j\le d}G_j$. Discard every $x\in P$ for which
\[
                \operatorname{pr}_{>d}\omega(\ldots,x,\ldots)=0
\]
for every operation, every slot and all other inputs in $G$. The dimension of the resulting vector-space quotient is the cut rank. In the Fibonacci chains on \atp{fibonacci}, once the first product has been made, at most the two latest lines can still enter later products. In that example the update from two consecutive degrees $u,v$ to the next pair reads
\[
             \binom{v}{u+v}=
             \begin{pmatrix}0&1\\1&1\end{pmatrix}\binom uv .
\]
The characteristic polynomial $t^2-t-1$ recovers the golden ratio as the base directly, even though this core lacks a finite basis.

An interval between occupied degrees $a<b$ has cost $n=\sum_{a<j\le b}\dim G_j$ and gain $\log_2(b/a)$. A sequence is optimizing when $n\to\infty$ and the gain is $\sigma n+o(n)$.

\key{Suppose $C$ has a finite multilinear basis in a finite binary signature over a finite or algebraically closed field. If on some optimizing sequence only $o(n)$ interior occupied cuts have rank above a fixed $k$, then $\beta=\rho(A)$ for a nonnegative integer matrix $A$.}

\sub{Why integer entries?}
Expanding a later product to earlier inputs counts how often each input degree contributes. A repeatable block therefore gives a matrix of nonnegative multiplicities. The hard part is obtaining a return with the correct scale when one output admits competing decompositions. The proof first bounds how far back the needed inputs lie, then uses repeated multilinear tests to recover a common scaling. The exceptional ranks may grow arbitrarily large, provided their count is sublinear.
\foot{\textbf{Volume V}\enspace \bk{955}{Section 147.1}\sep \bk{1073}{Section 178}\sep \bk{1325}{Theorem 264.1}\sep \bk{1400}{Corollary 312.2}.}

\head{descent}{What does descent cost?}{15\quad PERIODS AND FIELD EXTENSIONS}
Consider a chain over a finite extension $E/K$ of degree $e$. Start with a seed and an active line, both of degree one. Each step produces a new line either by squaring the current one or by multiplying it with the seed. All unused products vanish. The degree updates are
\[
                     S(d)=2d,\qquad D(d)=d+1.
\]

\sub{Three steps at a time}
For the repeated word $SDS$, one period sends $d$ to $4d+2$. Starting from $d_0=1$ gives
\[
           d_j=\frac{5\cdot4^j-2}{3},\qquad
           d_1=6,\quad d_2=26,\quad d_3=106.
\]
After $j$ periods the excess over $E$ is $3j$. Restricting scalars to $K$ multiplies both dimensions by $e$. Keep the whole initial generating space, now of dimension $2e$. The length is unchanged because each scalar coefficient in a product can be absorbed into one of its inputs. A class containing all these restricted chains therefore has $\sigma\ge 2/(3e)$.

\sub{When does counting give equality?}
Let $a(h)$ be the largest number of leaves we can mark in a multilinear monomial of height at most $h$ so that signed alternation over the marked names is a nonidentity. Height here counts edges on a longest path. Suppose a positive-rate critical class $C$ in a finite binary signature satisfies
\[
                        \liminf_{h\to\infty}a(h)/h=1 .
\]
If it has a finite multilinear basis, Theorem 303.1 supplies a periodic step word and a selected extension degree $e$. For $q$ squares in $m$ steps,
\[
                       \sigma(C)=\frac{q}{em},\qquad
                       \sigma(C_{\overline K})=\frac qm .
\]
The coefficients need not repeat with the steps. The selection of $e$ matters because passing to an unnecessarily large field weakens the lower bound.

\key{A weighted cycle of $em$ positions, with one edge of weight $2^q$ and all others of weight one, has spectral radius $2^{q/(em)}$. This gives a concrete matrix in this case.}
\foot{\textbf{Volume V}\enspace \bk{1369}{Theorem 303.1}\sep \bk{1375}{Section 304 on recovering the period and field correction}.}

\head{cubic}{How much can cubic identities force?}{16\quad PAIRED ALTERNATION}
Take a multilinear monomial of height at most $h$. Select disjoint pairs of sibling leaves with the same operation at their respective parents. Mark the left member of each pair, or consistently mark the right. Alternate the marked names while keeping their partners fixed. Let $b(h)$ be the largest number of pairs for which the result is a nonidentity, or zero if there are none.

\sub{A test with two pairs}
For a single product and two left marks the test can read
\[
             (x_1y_1)(x_2y_2)-(x_2y_1)(x_1y_2).
\]
Suppose the matched products both equal $z$, the mismatched ones vanish, and $zz\ne0$. The test succeeds even in characteristic two. For many pairs a permutation moving any mark likewise creates a mismatch. No division by a factorial enters.

\key{For a class $V$ defined through degree three in a finite binary signature over any field,
\[
            \liminf_{h\to\infty}\frac{\log_2(1+b(h))}{h}
                         \ge \sigma(V_{\overline K})\ge\sigma(V).
\]
Criticality is unnecessary. The proof first finds a nonzero evaluation with many occurrences of one product $z$. The degree restriction permits separate copies of its two inputs with precisely the matching property above.}

\sub{A limit of the matrix criterion}
With positive rate this excludes the linear alternation growth on \atp{descent}, since $a(h)\ge b(h)$. Under criticality there is a further obstruction. For every fixed $k$, some $\varepsilon>0$ forces at least $\varepsilon n$ interior occupied cuts above rank $k$ in every sufficiently long interval of cost $n$ and gain at least $(\sigma-\varepsilon)n$.

Thus the sufficient hypothesis on \atp{matrices} fails. A different proof of a matrix representation remains possible. This distinction applies to the very class carrying the cubic basis. A critical subclass of a cubic parent can require identities of much higher degrees.
\foot{\textbf{Volume VI}\enspace \bk{1440}{Theorem 325.1}\sep \bk{1442}{Matching argument and Corollary 325.2}.}

\head{observe}{Can length tests recover the identities?}{17\quad INVERSE GENERATION}
The Fibonacci parent and core have identical maximum lengths at every budget. An observer can ask a more specific question. Impose an auxiliary class $T$ on both unknowns and compare the heights
\[
                      H(V\cap T)=\sup_N\Lambda_{V\cap T}(N).
\]
Here class height counts leaves, unlike the height of an individual tree.

\sub{What the original signature reveals}
Let $P(d)$ be the raw space of multilinear words on $d$ names, $I_V(d)$ its subspace of identities. The symmetric group permutes the names. Pass to the semisimple head by factoring out the intersection of all maximal submodules, and write $\overline I_V(d)$ for the image there. Then
\[
 \begin{aligned}
 H(V\cap T)\le H(W\cap T)\quad&\text{for every }T\\
  &\Longleftrightarrow\quad
      \overline I_W(d)\subseteq\overline I_V(d)\quad\text{for all }d\ge2 .
 \end{aligned}
\]
Indeed, intersection adds identity spaces. A degree survives when their sum is proper, which can be tested in the head. If inclusion fails, a maximal submodule contains $I_V(d)$ and misses some element of $I_W(d)$. Impose that submodule as degree-$d$ identities and kill every higher degree. Then $d$ survives only on the $V$ side. In characteristic zero the head retains everything. In characteristic $p$, truncate one unrestricted binary product above degree $p$. Adding a nonzero radical submodule in degree $p$ changes the theory invisibly to these height tests.

\sub{Give the observer one more operation}
Adjoin a free binary symbol to obtain $V^+$ and $W^+$. A test may constrain this symbol. Distinct ordered combs with $t$ leaves on a single generator supply $2^{t-2}$ shapes. To distinguish $d$ inputs take $t=2+\lceil\log_2 d\rceil$ and assign a different comb to each. An identity separating the classes in degree $d$ can now separate lengths $td$ and at most $td-1$.

For example, to distinguish two inputs using one generator $x$ and the new product $\star$, use $(x\star x)\star x$ and $x\star(x\star x)$. The test can assign their values independently, while both inputs cost exactly three leaves. This uniform cost preserves the original grading up to a common factor.

\key{Over every field, $V\subseteq W$ exactly when $\Lambda_{V^+\cap T}(N,1)\le\Lambda_{W^+\cap T}(N,1)$ for every $N$ and every finitely based finite-height test in the enlarged signature.}
\foot{\textbf{Volume VII}\enspace \bk{1611}{Theorem 127.1 and Example 127.2}\sep \bk{1613}{Theorem 127.6}\sep \bk{1614}{Construction of the marks}.}

\head{decide}{Can a computed rate be compared exactly?}{18\quad DECISION PROBLEMS}
Fix a rational threshold $q=a/b$ with integers $0<a<b$ and a field of characteristic zero. In a suitable fixed finite binary signature, neither $\sigma>q$ nor $\sigma=q$ is decidable from finite lists of integral multilinear identities. This holds even for commutative products, identities of degree at most three and rational rates admitting uniform approximation.

\sub{Save one dimension on a return}
A Post correspondence instance consists of pairs of words. A solution is a nonempty sequence of pair indices whose upper and lower concatenations coincide. The construction makes two successive visits to a distinguished state certify a solution. Let $n$ be the length of a shortest solution, or $\infty$ if none exists. The resulting rates are
\[
       \sigma=
       \begin{cases}
          a/b,&n=\infty,\\
          an/(bn-1),&n<\infty.
       \end{cases}
\]
The shortest return uses $bn-1$ dimensions for gain $an$. Relative to an instance without a solution, the first change in $M(B)$ occurs at $B=b(n+1)-1$. For $(a,b)=(1,2)$ this gives the following values.

\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}Yrrrr@{}}
\toprule
\textbf{Shortest solution $n$}&1&2&3&10\\\midrule
Rate & $1$ & $2/3$ & $3/5$ & $10/19$\\
First differing excess &3&5&7&21\\\bottomrule
\end{tabularx}\par\endgroup

At finite $n$ the increase is $a/[b(bn-1)]$. Searching only short solutions therefore suffices for any prescribed absolute accuracy. For this family each $M(B)$ is computable from the instance. No computable stopping rule settles exact equality on all inputs.

\sub{When weak comparison is decidable}
Assume instead the finite presentation, positive critical rate and cut hypotheses on \atp{matrices}, over a finite field given by tables or a computable algebraically closed field. Then $2^\sigma\ge z$ is decidable for positive real algebraic $z$. A search for repeatable blocks supplies a lower certificate even at equality, while a finite budget can certify strict failure.
\foot{\textbf{Volume VII}\enspace \bk{1644}{Theorem 301.1}\sep \bk{1648}{First differing budget}\sep \bk{1651}{Theorem 313.1}.}

\head{select}{What does it cost to choose a core?}{19\quad COMPUTABLE SELECTION}
An approximation procedure for the rate need not tell us which identities preserve it. Suppose a parent $V$ of positive rate is presented by a computably enumerable list over a finite or computable algebraically closed field. An oracle $A$ supplies arbitrarily accurate approximations to $\sigma(V)$. Its Turing jump $A'$ answers whether a given computation with oracle $A$ will halt.

\sub{A search that stops only on a drop}
Write $R_j$ for the finite list printed after $j$ steps. For an additional candidate identity $f=0$, finite approximation gives
\[
           \sigma(V\cap\{f=0\})=
              \inf_{j,b\ge1}\frac{\log_2 M_{R_j\cup\{f=0\}}(b)}{b}.
\]
Each entry admits effective upper approximations. Search for one below a certified lower approximation to the parent rate. The search stops exactly when adjoining the law lowers the rate.

Now enumerate all candidate laws. At each stage include those previously accepted in the finite tests. Ask $A'$ whether the new search halts, and accept the candidate precisely when it does not. The intersection retains the rate by \atp{cores}. Each rejected identity would still lower it at the limit, so these decisions describe the entire theory of one critical core.

\key{At a computable rate the ordinary halting oracle $0'$ suffices. With an arbitrary computably enumerable parent, $0''$ suffices. The upper bound can be sharp even when the core is unique.}

\sub{A matching obstruction}
For every $0<\theta\le1$ approximable from above by a computable decreasing rational sequence, a decidable integral parent has rate $\theta$, computable finite maxima and a unique core. Over computable fields this core's theory has exactly the Turing degree of the jump of $\theta$. The examples use identities of unbounded degree. Whether a finite presentation can preclude every effective core remains open.
\foot{\textbf{Volume VII}\enspace \bk{1583}{Lemma 104.1 and Theorem 104.2}\sep \bk{1597}{Theorem 105.6}\sep \textbf{VIII}\enspace \bk{1726}{Synthesis}.}

\head{audit}{Do 25 repetitions prove periodicity?}{20\quad AN EXACT FINITE CHECK}
Return to the minimum $I(s)$ on \atp{price}. At $s=13/24$ the inverse formula chooses pairs $(m_i,d_i)$ of multipliers and delays by a phase $t$, initially zero. Put
\[
                 \delta=\frac2{13},\qquad
                 \gamma=3-\frac{24}{13}\log_2 3 .
\]
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}Ylll@{}}
\toprule
\textbf{Current phase}&\textbf{Letter}&$(m_i,d_i)$&\textbf{Next phase}\\\midrule
$0\le t<\gamma$ & $X$ & $(2,0)$ & $t+1-\delta$\\
$\gamma\le t<\delta$ & $Z$ & $(3,1)$ & $t-\gamma$\\
$\delta\le t<1$ & $Y$ & $(2,1)$ & $t-\delta$\\\bottomrule
\end{tabularx}\par\endgroup

\sub{A small drift with a visible consequence}
Starting at zero, the first seven letters are $V=XY^5Z$. The phase increases by $\Delta=1/13-\gamma$ over this block. For every starting phase $0\le t<\gamma$ the same block applies. Indeed, after $X$ and five $Y$ steps the phase is $t+1/13$, in the interval for $Z$.

Now $24\Delta<\gamma<25\Delta<\delta$. These comparisons can be made exactly by clearing denominators and comparing integer powers of two and three. The first 175 letters therefore consist of 25 copies of $V$. Letter 176 is $Z$, where repeating $V$ would give $X$.

\sub{How close is the false prediction?}
The coefficient is determined by
\[
                 \frac1{I(s)}-1=\sum_{i\ge0}\frac{d_i}{m_0\cdots m_i}.
\]
One block contributes $94/192$ and discounts the tail by $1/192$. Repeating it forever predicts $94/191$ for the sum, hence $191/285$ for $I(s)$.

\key{After $240$ letters let $D=\prod_{i=0}^{239}m_i$. Since $d_i\le1$ and $m_i\ge2$, the omitted tail lies in $[0,1/D]$. Appendix Z.43 certifies
\[
            1.9445\,10^{-60}<\frac{191}{285}-I(13/24)<1.9446\,10^{-60}.
\]
The first differing letter settles the proposed repetition. The tail estimate measures what that error costs.}
\foot{\textbf{Volume IV}\enspace \bk{702}{Theorem 295.1, rule (295.2)}\sep \textbf{VIII}\enspace \bk{1790}{Appendix Z.43}\sep \bk{1791}{Certified interval}.}

\head{frontier}{What does a finite list of laws control?}{21\quad OPEN QUESTIONS}
In the unrestricted binary case, the least excess $B(d)$ for exact length $d$ is the shortest length $\ell(d)$ of an addition chain from $1$ to $d$. Each step adds two earlier terms, with repetition allowed. The jumps on \atp{gap} form such a chain. Conversely, take one basis vector for each degree of a shortest chain and specify just one ordered product giving each new vector. The grading prevents an earlier appearance. Thus $B(7)=4$ while $B(8)=3$.

Once we impose identities, one nonzero product can force additional products to be nonzero. Which lengths and degree patterns remain possible?

\sub{Can finitely many identities force slower growth?}
The construction on \atp{slow} reaches the lower scale $4\log_2 N/\log_2\log_2 N$ with an infinite list. Can a finite multilinear list even have unbounded $\Lambda(N)=o(\log N)$? If so, can a finite list attain that asymptotic equivalent? The second assertion would imply the first.

\sub{Can the large cuts be avoided?}
Under the finite-basis, field and criticality hypotheses on \atp{matrices}, ask whether some optimizing sequence admits a fixed bound on the cut ranks outside $o(n)$ occupied cuts. Changing the generators may help, provided the loss of logarithmic gain is $o(n)$. An affirmative answer would give a matrix description of the base. The obstruction on \atp{cubic} makes the existence of a positive-rate critical class with a cubic basis especially important. Such a class in this setting would give a negative answer.

\sub{Where do the degrees concentrate?}
For actual excess $B>0$, let $d_i$ be the degrees above one with multiplicities and $L$ the last degree. The empirical measure
\[
                  B^{-1}\sum_{i=1}^B\delta_{\log_L d_i}
\]
distinguishes early growth from a final burst. Assume $\log_2\Lambda(B+k,k)\sim cB^\alpha$ uniformly in $k$, with $0<\alpha<1$ and $c>0$. Which families of weak limits occur for fixed $k$ as $B\to\infty$ and $\log_2 L\sim cB^\alpha$? Promoting directions on \atp{cuts} can change $k$.

\foot{\textbf{Volumes I, II, V and VIII}\enspace \bk{17}{Addition chains}, \bk{361}{the uniform law (59.1)}, \bk{1078}{Problem 179.2}, \bk{1692}{Problem 142.8} and \bk{1695}{Problem 142.17}. The open questions here are relative to this edition.}

\head{atlas}{Where to find the proofs}{22\quad SOURCE GUIDE}
The first column opens the individual volume. The third column links selected results in the \bk{1}{collected edition}. The final column returns to the corresponding discussion here. Result numbers refer to web edition w001. If a link opens at the first page, search the PDF for the result number.

\begingroup\smalltab\renewcommand{\arraystretch}{1.41}
\begin{tabularx}{\linewidth}{@{}lY>{\raggedright\arraybackslash}p{.252\linewidth}>{\raggedright\arraybackslash}p{.129\linewidth}@{}}
\toprule
\textbf{Vol.}&\textbf{Title}&\textbf{Selected results}&\textbf{Survey pp.}\\\midrule
\vol{01}{3}{I}&Foundations and generator bounds&\bk{24}{6.4}, \bk{41}{68.1}, \bk{43}{68.3}&\pg{map}{2}--\pg{generators}{7}\\
\vol{02}{3}{II}&Growth laws and realization&\bk{163}{10.2}, \bk{335}{51.3}&\pg{laws}{8}--\pg{realize}{9}\\
\vol{03}{3}{III}&Critical classes and their representations&\bk{413}{98.8}, \bk{444}{102.1}, \bk{447}{102.6}&\pg{cores}{10}--\pg{fibonacci}{11}\\
\vol{04}{3}{IV}&Sharp bounds and multilinear codimensions&\bk{741}{351.2}, \bk{755}{357.2}, \bk{702}{295.1}&\pg{slow}{12}--\pg{price}{13}, \pg{audit}{21}\\
\vol{05}{3}{V}&Arithmetic of growth rates&\bk{901}{126.8}, \bk{1325}{264.1}, \bk{1369}{303.1}, \bk{1400}{312.2}&\pg{fields}{14}--\pg{descent}{16}, \pg{frontier}{22}\\
\vol{06}{3}{VI}&Finite bases and low-degree identities&\bk{1440}{325.1}, \bk{1442}{325.2}&\pg{cubic}{17}\\
\vol{07}{3}{VII}&Inverse problems and computability&\bk{1611}{127.1}, \bk{1644}{301.1}, \bk{1583}{104.2}&\pg{observe}{18}--\pg{select}{20}\\
\vol{08}{3}{VIII}&Problems, synthesis and computational appendices&\bk{1790}{Z.43}, \bk{1692}{142.8}, \bk{1695}{142.17}&\pg{audit}{21}--\pg{frontier}{22}\\
\bottomrule
\end{tabularx}\par\endgroup
\sub{How to compare growth assertions}
\textbf{Start with the quantifier.} On \atp{gap} one may choose the multiplication anew for each requested length. On \atp{laws} the identities remain fixed while the dimension grows. On \atp{cores} even the choice of a subclass matters. The \bk{7}{hypothesis guide} lists the assumptions that change between these questions.

\textbf{Check the normalization.} Read the \bk{9}{notation page} before comparing measurements. A rate for excess dimension can agree with the rate for total dimension even when the numbers of generators realizing the two finite maxima differ. For the converse task of learning identities from length data, start at the \ov{11}{inverse problems}.

\textbf{Track the field.} A geometric rate on \atp{fields} uses an algebraically closed field. A finite extension can still affect a specific construction over its field of definition. Follow \atp{descent} for an explicit calculation in which enlarging the scalars changes the number of dimensions charged for one period.

\foot{\textbf{Navigation}\enspace The \gd{1}{contents and reading guide} gives the chapters by volume. The \bk{8}{companion-paper guide} links the shorter studies to the monograph. Use result numbers when switching between editions with different pagination.}

\head{references}{Related work and references}{23\quad LITERATURE AND SCOPE}
\sub{Length of a pair and growth of a class}
\textbf{Addition chains.} When each step adds two previous degrees, the arithmetic problem is the addition-chain problem \cite{Brauer}. On \atp{frontier} it gives the exact excess for unrestricted multiplication. An imposed identity can annihilate a formally valid product.

\textbf{Characteristic sequences.} Guterman and Kudryavtsev \cite{GK,GKV} use word lengths to bound and classify attainable lengths of nonassociative algebras. Compare the jumps on \atp{gap}. Here $L(A,S)$ fixes $S$, and each input costs one, even a unit.

\textbf{Identities.} Restrictions on multiplication can sharply reduce length \cite{GKS}. Maximizing over a class defined by identities leads to the converse problem on \atp{observe}. How much of the identity space do these maxima determine?

\textbf{Codimensions.} For one finite-dimensional algebra in characteristic zero the codimensions are exponentially bounded \cite{GSZ}. On \atp{price} an identity must hold throughout a class. This can leave a much larger quotient, which motivates the scale $d\log d$.

\sub{References}
\begingroup\fontsize{10.2}{12.45}\selectfont
\renewcommand{\section}[2]{}
\endgroup
\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT assisted with the exposition, examples, proof sketches, literature checks and \LaTeX{} source. The six multiplication tables on \atp{gap} and the 240-step interval on \atp{audit} were checked by exact arithmetic. The longer arguments are outlined here with references to the proofs in \cite{Book}.}
\label{lastpage}
\end{document}